\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\relu}{\rho}
\newcommand{\co}[1]{\mathsf{#1}}
\newcommand{\ind}[1]{[\![#1]\!]}

\newcommand{\tent}{\tau}
\newcommand{\pair}{\mathrm{pr}}
\newcommand{\clr}{\mathrm{clr}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\hd}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\title{One looped transformer with fixed weights for tasks from seven benchmarks}
\author{Sebastian Senge}
\address{Independent Researcher}
\date{}

\begin{document}

\begin{abstract}
One transformer block, applied in a loop with one fixed set of weights, answers tasks from seven public benchmarks: all 422,786 puzzles of the Sudoku-Extreme test file, 1,000 of 1,000 mazes of Maze-Hard, 2,700 of 2,700 random 3-SAT formulas of SATLIB, 1,000 of 1,000 plan generation problems of PlanBench, 250 of 250 items of each of two tasks of BIG-Bench Hard and 180 of 180 items of each of two tasks of BIG-Bench Extra Hard, and 501,561 of 502,800 final answers of the 30 tasks of CLRS-Text, where every difference to the reference is counted as an error. The weights are not trained. They are compiled from a program: each pass through the block executes one instruction of a small accumulator machine, and the program holds ten routines, which are ordinary algorithms for search, graph traversal and parsing, and a dispatcher that recognizes the task from the characters of the prompt. The prompt is the only input, with one prompt format per task, and the answer is read from the final state of the tokens. A second weight file with the same block design answers 200 of 200 breadth-first search items and 200 of 200 parent items of long GraphWalks prompts. We give the formulas of the block, prove from them that one pass executes one instruction under stated assumptions on the size of the numbers, and describe the compiler, the tests and the limits. This is a construction and not learning, and a machine that runs programs could in principle hold any solver.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Looped transformers and written weights}
A looped transformer applies the same block of layers again and again to its own output, so that the depth of the computation is the number of passes and not the number of layers. If the block is a fixed function of the whole state, the loop is a machine: the state plays the role of the memory and the processor, and one pass is one step. The question of this paper is how far such a machine can be pushed when the weights are not found by training but written by a program, and what one then measures on public benchmarks.

There are two ways to obtain the weights of a network that solves a task. Training searches for them from examples. Writing them means to compile a program, so that the function computed by every weight is known. A written network says nothing about what training finds. What it gives is a fixed point of comparison: a network of known size, with a known algorithm inside, whose answers on a benchmark can be counted without any variance from training. It is also an exact statement about what a transformer block can hold.

\subsection{Previous results}
In \cite{lwsp} transformers with written weights are given for Maze-Hard, Sudoku-Extreme, SATLIB, three domains of PlanBench, two tasks each of BIG-Bench Hard and BIG-Bench Extra Hard, two tasks of CLRS-Text (strongly connected components and longest common subsequence), the breadth-first search of GraphWalks and the Tower of Hanoi with up to 20 disks. Each task has its own network, and the reported accuracy is $100\,\%$ on each, for Sudoku-Extreme on 141,040 puzzles of the test file. Its code repository adds a third task of CLRS-Text, the minimum spanning tree, with 16,269 of 16,400; the other 131 answers are different minimum spanning trees of the same total weight. The maze network has 19,936 weights, of which 922 are nonzero, and runs for 1,800 loops. Combining many written modules in one transformer is named there as open.

Computers inside transformers are known. Looped transformers that execute programs were constructed in \cite{gian}. A looped computer with 22 instructions in 8 layers that runs programs compiled from C, held in the state, is given in \cite{loom}; its examples include a Sudoku solver. The transformer of \cite{tvm} executes arbitrary WebAssembly programs, given in the prompt or built into the weights, and its examples also include a Sudoku solver. Such a machine could in principle hold all solvers used here. It was proved in \cite{graphsim} that one looped transformer can simulate several graph algorithms. A compiler from Python to looped transformers is given in \cite{wspc}, with 26 separate networks, among them one that solves all 1,000 mazes of Maze-Hard, small solvers for Sudoku constraint propagation and 3-SAT, and a processor whose program is part of the input. A trained transformer that executes programs of a small language, given in the prompt, is described in \cite{micropy}.

\subsection{What is new}
The contribution of this paper is a concrete network and its measurement: one weight file for the tasks of Table~\ref{tab:main}, with the counts given there. To our knowledge, no single network, trained or written, was reported before with these results on all of these tasks. The construction itself is not claimed to be new in principle, because a machine that runs programs can hold any solver, as the works above show. The paper gives the formulas of the block in full, so that the network can be rebuilt from the text, a proof that one pass executes one instruction, the compiler chain, the ten routines and the test protocol.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{p{0.07\textwidth}|p{0.83\textwidth}}
Work & What it gives, as summarized in this paper\\\hline
\cite{lwsp} & Written weights with $100\,\%$ on tasks from all these benchmarks, a separate network for each task; 2 of the 30 tasks of CLRS-Text and a third in its code repository; 141,040 puzzles of Sudoku-Extreme; GraphWalks search; a maze network with 19,936 weights and 1,800 loops; combining many modules in one transformer named as open.\\
\cite{gian} & Construction of looped transformers that execute programs.\\
\cite{loom} & A looped computer with 22 instructions in 8 layers that runs programs compiled from C, held in the state; examples include a Sudoku solver.\\
\cite{tvm} & A transformer that executes arbitrary WebAssembly programs, given in the prompt or built into the weights; examples include a Sudoku solver.\\
\cite{graphsim} & A proof by construction that looped transformers simulate graph algorithms, also several at once.\\
\cite{wspc} & A compiler from Python to looped transformers; 26 separate networks, 24 of them halting at exact fixed points, among them Maze-Hard (1,000 of 1,000) and a processor whose program is part of the input.\\
\cite{micropy} & A trained transformer with 59.5M parameters that executes programs of a small language given in the prompt, step by step.\\
here & One written weight file; the program is inside the weights and the prompt holds only the task; tasks from seven benchmarks with the counts of Table~\ref{tab:main}; the answer is read from the final state, without a trace of steps (final answers only for CLRS-Text).
\end{tabular}
\caption{Comparison with the works discussed in Section~\ref{sec:compare}.}\label{tab:compare}
\end{table}

\subsection{Organization}
Section~\ref{sec:machine} defines the machine and the block, layer by layer, with every formula. Section~\ref{sec:proof} proves that one pass executes one instruction. Section~\ref{sec:compile} describes the way from a program to the weights, and Section~\ref{sec:programs} the ten routines. Section~\ref{sec:tests} gives the tests and all results, Section~\ref{sec:compare} the comparison with other work, and Section~\ref{sec:limits} the scope and limits. The appendix holds the instruction table and the counts of all CLRS-Text tasks.

\section{The machine}\label{sec:machine}

\subsection{State and tokens}
The network has $N=M+1$ tokens. Each token is a row of $D=23$ numbers, called coordinates. Token $0$ is the processor. It holds the program counter $\co{pc}$, the accumulator $\co a$, an index register $\co x$ and a halt flag $\co{halt}$. Every other token is one memory cell $j\in\{1,\dots,M\}$ and holds one whole number in the coordinate $\co v$. The prompt starts at token $1$, one ASCII character per token, with $\co v$ equal to the ASCII code; all remaining cells hold $0$. The number $N$ is fixed by the weights, so the prompt is padded with empty cells up to the memory size. The answer is read from a fixed range of cells, the output range.

A \emph{machine state} is $s=(\mathrm{mem},\mathrm{pc},a,x,\mathrm{halted})$ with $\mathrm{mem}=(\mathrm{mem}_0,\dots,\mathrm{mem}_M)$, $\mathrm{mem}_0=0$, all entries signed integers. The \emph{encoding} $E(s)\in\mathbb R^{N\times D}$ has in row $0$ the values $\co{pc},\co a,\co x,\co{halt}$, in row $j\ge1$ the value $\co v=\mathrm{mem}_j$, the constant coordinates of Table~\ref{tab:coord} in every row, and zeros elsewhere.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{p{0.2\textwidth}|p{0.13\textwidth}|p{0.55\textwidth}}
Coordinates & Kind & Role\\\hline
$\co{one}$ & constant & equal to $1$ in every row; gives the biases\\
$\co{cpu}$ & constant & $1$ in row $0$, $0$ elsewhere\\
$\co{mask}$ & constant & $1$, except $0$ in the output range; used only by the readout\\
$\co p$ & constant & $j$ in row $j\ge1$, and $-1$ in row $0$\\
$\co v$ & memory & the value of the cell (row $0$: always $0$)\\
$\co{pc},\co a,\co x,\co{halt}$ & processor & program counter, accumulator, index register, halt flag; row $0$ only\\
$\co{base},\co{idx},\co{store},\co{data}$ & transient & operand address, index flag, store flag and the old accumulator, broadcast to all rows\\
$\co{lo},\co{hi},\co{reset},\co{tax}$ & transient & fields of the fetched instruction (immediate, register moves); row $0$ only\\
$\co{txa},\co{sub},\co{jn},\co{jz}$ & transient & fields of the fetched instruction (subtraction, branch corrections); row $0$ only\\
$\co{neg},\co{zero}$ & transient & sign test of the old accumulator; later the marker of the addressed cell and the value read\\\hline
\end{tabular}
\caption{The 23 coordinates. Transient coordinates are zero in every row at the start and at the end of a pass.}\label{tab:coord}
\end{table}

In the weight file the coordinates have the indices $0$ to $22$ in the order of Table~\ref{tab:coord}, except that $\co{data}$ comes last.

\subsection{The instruction set}
The machine has twelve instructions (Table~\ref{tab:isa} in the appendix). Four of them address memory: $\mathrm{LDA}$ loads the cell into the accumulator, $\mathrm{STA}$ stores the accumulator into the cell, $\mathrm{ADD}$ and $\mathrm{SUB}$ add or subtract the cell. A memory instruction with argument $k$ may be \emph{indexed}; then the address is $k+x$. The instructions $\mathrm{LDI}$ and $\mathrm{ADI}$ load or add a constant, $\mathrm{TAX}$ and $\mathrm{TXA}$ move between accumulator and index register, $\mathrm{JMP}$, $\mathrm{JN}$, $\mathrm{JZ}$ jump unconditionally, if the accumulator is negative, or if it is zero, and $\mathrm{HLT}$ halts. The tests of $\mathrm{JN}$ and $\mathrm{JZ}$ look at the accumulator before the instruction.

A program is a sequence of $n_P$ instructions with $1\le n_P\le 2^{15}$ in the first network (and $n_P\le2^{16}$ in the second, where the builder also checks the size of the fetch sums, see Section~\ref{sec:compile}), jump targets in $[0,n_P)$, $\iota=0$ for every instruction that does not address memory, addresses of memory instructions with $|k|\le R$ and all arguments with $|k|<B$. Here $B$ and $R$ are constants of the construction: $B=2^{40}$ and $R=2^{20}$ in the first network. Numbers of the machine are integers with absolute value below $B$.

The step function $\mathrm{step}$ is defined as follows. On a halted state it returns the state unchanged. Otherwise let $I=(\mathrm{op},k,\iota)$ be the instruction at $\mathrm{pc}$, with $\iota=1$ if it is indexed. For a memory instruction the address is $\varepsilon=k+\iota x$, and it must satisfy $1\le\varepsilon\le M$. The program counter becomes $\mathrm{pc}+1$, and then:
$\mathrm{LDA}$: $a\leftarrow\mathrm{mem}_\varepsilon$; $\mathrm{STA}$: $\mathrm{mem}_\varepsilon\leftarrow a$; $\mathrm{ADD}$: $a\leftarrow a+\mathrm{mem}_\varepsilon$; $\mathrm{SUB}$: $a\leftarrow a-\mathrm{mem}_\varepsilon$; $\mathrm{LDI}$: $a\leftarrow k$; $\mathrm{ADI}$: $a\leftarrow a+k$; $\mathrm{TAX}$: $x\leftarrow a$; $\mathrm{TXA}$: $a\leftarrow x$; $\mathrm{HLT}$: $\mathrm{pc}$ stays and $\mathrm{halted}$ becomes true; $\mathrm{JMP}$: $\mathrm{pc}\leftarrow k$; $\mathrm{JN}$: $\mathrm{pc}\leftarrow k$ if $a<0$; $\mathrm{JZ}$: $\mathrm{pc}\leftarrow k$ if $a=0$. The step is \emph{defined} if no exception occurs: the address is in range, $|a|<B$ afterwards and $0\le\mathrm{pc}<n_P$ afterwards. The initial state for a prompt $t$ has $\mathrm{mem}_j=$ the ASCII code of the $j$-th character for $1\le j\le|t|$, zeros elsewhere, and $\mathrm{pc}=a=x=0$. The prompt must be ASCII without the NUL character and shorter than the input limit of the program. The readout of a state is the string of the characters $\mathrm{chr}(\mathrm{mem}_j)$ for $j$ in the output range with $\mathrm{mem}_j\ne0$.

\subsection{The block}\label{sec:block}
The block has four residual sublayers. Sublayers 2 and 4 start with an attention head. A sublayer maps the state $h\in\mathbb R^{N\times D}$ to $h+\mathrm{head}(h)$ if it has a head, and then to $h+\mathrm{MLP}(h)$, where the MLP acts on every row separately. An MLP is a list of units; a unit $\relu(\ell)\mapsto w$ with a linear form $\ell$ in the coordinates and an output vector $w$ adds $\relu(\ell(h_j))\,w$ to row $j$, with $\relu(t)=\max(t,0)$. There are no biases besides the constant coordinate $\co{one}=1$, and no normalization. Figure~\ref{fig:block} shows the flow. We use three abbreviations. For a linear form $s$, an output vector $w$ and a bias form $b$,
\[
\pair_b(s\mapsto w)\quad\text{denotes the two units}\quad \relu(s+b)\mapsto w,\qquad \relu(-s+b)\mapsto -w .
\]
A \emph{gate} is $\pair_{G(f-1)}$ for a flag form $f$ and a size $G\in\{B,2B\}$. The \emph{clearing units} are $\clr^+(c)=\big(\relu(c)\mapsto-c\big)$ and $\clr^{\pm}(c)=\pair_0(c\mapsto-c)$. Constants $B$ and $R$ are as above; $\co{one}$ is written as $1$. A coordinate name in an input form denotes the linear form that reads this coordinate, and in an output vector it denotes the unit vector of this coordinate; so $\relu(\co{lo})\mapsto\co a-\co{lo}$ adds $\relu(\co{lo})$ to the coordinate $\co a$ and subtracts it from $\co{lo}$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
  box/.style={draw,rounded corners=2pt,minimum width=4.6cm,minimum height=0.85cm,align=center},
  att/.style={box,fill=blue!8},
  mlp/.style={box,fill=orange!12},
  io/.style={draw,dashed,rounded corners=2pt,minimum width=4.6cm,minimum height=0.7cm,align=center},
  lab/.style={font=\footnotesize,align=left,anchor=west,text width=6.3cm},
  arr/.style={-{Stealth[length=2mm]}}]
\node[io] (in) at (0,0) {state $E(s)$};
\node[mlp] (m1) at (0,-1.3) {MLP 1: fetch\\$n_P+3$ units};
\node[att] (h1) at (0,-2.6) {uniform head 1 ($Q=K=0$)};
\node[mlp] (m2) at (0,-3.9) {MLP 2: prepare\\32 units};
\node[mlp] (m3) at (0,-5.2) {MLP 3: select\\8 units};
\node[att] (h2) at (0,-6.5) {uniform head 2 ($Q=K=0$)};
\node[mlp] (m4) at (0,-7.8) {MLP 4: finish\\9 units};
\node[io] (out) at (0,-9.1) {state $E(\mathrm{step}(s))$};
\foreach \a/\b in {in/m1,m1/h1,h1/m2,m2/m3,m3/h2,h2/m4,m4/out}{\draw[arr] (\a) -- (\b);}
\draw[arr] (out.west) -- ++(-0.7,0) |- node[pos=0.25,left,align=center,font=\footnotesize]{repeat until\\the state does\\not change} (in.west);
\node[lab] at (2.7,0) {pc, $a$, $x$, halt in row 0; $\mathrm{mem}_j$ in row $j$};
\node[lab] at (2.7,-1.3) {row 0 receives the fields of the instruction at pc; the signs of the old $a$};
\node[lab] at (2.7,-2.6) {average over all tokens: address, index flag, old $a$, store flag, sent to every row};
\node[lab] at (2.7,-3.9) {branch, immediate, register moves in row 0; marks the addressed cell};
\node[lab] at (2.7,-5.2) {the marked cell writes $a$ (STA) or puts its value in $\co{zero}$};
\node[lab] at (2.7,-6.5) {sum of $\co{zero}$ over all tokens: the value read};
\node[lab] at (2.7,-7.8) {row 0 adds or subtracts the value read; transient coordinates cleared};
\end{tikzpicture}
\caption{One pass of the block. Every box adds its output to the state. Only the uniform heads let the tokens communicate.}\label{fig:block}
\end{figure}

\hd{Sublayer 1: fetch (MLP 1, width $n_P+3$).}
For an instruction $I_i=(\mathrm{op},k,\iota)$ at address $i$ let $f_i\in\mathbb R^{D}$ be the vector of fields with the following nonzero coordinates:
\begin{align*}
&\co{pc}: 0\ \text{if}\ \mathrm{op}=\mathrm{HLT},\quad k-i\ \text{if}\ \mathrm{op}=\mathrm{JMP},\quad 1\ \text{otherwise};\qquad \co{halt}:\ind{\mathrm{op}=\mathrm{HLT}};\\
&\co{base}: k\ \text{if}\ \mathrm{op}\in\{\mathrm{LDA,STA,ADD,SUB}\},\ \text{else}\ 0;\qquad \co{idx}:\iota;\qquad \co{store}: -\ind{\mathrm{op}=\mathrm{STA}};\\
&(\co{hi},\co{lo}):\ \text{the pair with}\ k=\co{hi}\cdot R+\co{lo},\ 0\le\co{lo}<R,\ \text{if}\ \mathrm{op}\in\{\mathrm{LDI,ADI}\},\ \text{else}\ (0,0);\\
&\co{reset}:\ind{\mathrm{op}\in\{\mathrm{LDI,LDA,TXA}\}};\quad \co{tax}:\ind{\mathrm{op}=\mathrm{TAX}};\quad \co{txa}:\ind{\mathrm{op}=\mathrm{TXA}};\quad \co{sub}:\ind{\mathrm{op}=\mathrm{SUB}};\\
&\co{jn}: k-i-1\ \text{if}\ \mathrm{op}=\mathrm{JN},\qquad \co{jz}: k-i-1\ \text{if}\ \mathrm{op}=\mathrm{JZ}.
\end{align*}
With $f_{-1}=f_{-2}=0$ the MLP has the $n_P$ units
\[
\relu\big(\co{pc}+(1-i)\,\co{cpu}-n_P\,\co{halt}\big)\mapsto f_i-2f_{i-1}+f_{i-2}\qquad(0\le i<n_P),
\]
and three more units that test the old accumulator:
\[
\relu(\co{cpu}-\co a)\mapsto\co{zero},\qquad \relu(-\co a)\mapsto\co{neg}-2\,\co{zero},\qquad \relu(-\co a-\co{cpu})\mapsto\co{zero}-\co{neg}.
\]

\hd{Sublayer 2: broadcast and preparation (head 1, MLP 2, width 32).}
Head 1 has $Q=K=0$ and four value columns $V$ with output matrix $O$ (Section~\ref{sec:uniform}): the linear forms
\[
-\co{base}+2B\,\co{idx}\ \to\ \co{base},\qquad
-\co{base}-\co x-2B\,\co{idx}\ \to\ \co{idx},\qquad
\co a\ \to\ \co{data},\qquad
-\co{store}\ \to\ \co{store}
\]
are summed over all tokens and the sums are added to every row. MLP 2 has the units
\begin{align*}
&\text{(a)}\ \pair_{B(\co{neg}-1)}(\co{jn}\mapsto\co{pc}),\qquad \text{(b)}\ \pair_{B(\co{zero}-1)}(\co{jz}\mapsto\co{pc}),\\
&\text{(c)}\ \pair_0(\co{hi}\mapsto R\,\co a-\co{hi}),\qquad \text{(d)}\ \relu(\co{lo})\mapsto\co a-\co{lo},\\
&\text{(e)}\ \pair_{B(\co{reset}-1)}(\co a\mapsto-\co a),\qquad \text{(f)}\ \pair_{2B(\co{tax}-1)}(\co a-\co x\mapsto\co x),\qquad \text{(g)}\ \pair_{B(\co{txa}-1)}(\co x\mapsto\co a),\\
&\text{(h)}\ \clr^+(\co c)\ \text{for}\ \co c\in\{\co{reset},\co{tax},\co{txa},\co{neg},\co{zero}\},\quad \clr^{\pm}(\co c)\ \text{for}\ \co c\in\{\co{base},\co{idx},\co{jn},\co{jz}\},\\
&\text{(i)}\ \text{for}\ z\in\{\co{base}+\co p,\ \co{idx}+\co p+2B\}:\quad \relu(z+1)\mapsto\co{neg},\ \ \relu(z)\mapsto-2\,\co{neg},\ \ \relu(z-1)\mapsto\co{neg}.
\end{align*}
The units (a) to (g) are $2+2+2+1+2+2+2=13$ units, (h) has $5+8=13$ and (i) has $6$, together $32$.

\hd{Sublayer 3: select (MLP 3, width 8).}
\begin{align*}
&\text{(a)}\ \pair_{B(\co{neg}-\co{store}-1)}(\co v\mapsto\co{zero}),\qquad \text{(b)}\ \pair_{2B(\co{neg}+\co{store}-2)}(\co{data}-\co v\mapsto\co v),\\
&\text{(c)}\ \clr^+(\co{neg}),\ \clr^+(\co{store}),\ \clr^{\pm}(\co{data}).
\end{align*}

\hd{Sublayer 4: read and finish (head 2, MLP 4, width 9).}
Head 2 has one column, $\co{zero}\to\co{base}$, summed over all tokens and added to every row. MLP 4 has the units
\[
\pair_{B(\co{cpu}-1)}(\co{base}\mapsto\co a),\qquad \pair_{B(\co{sub}-1)}(\co{base}\mapsto-2\,\co a),\qquad \clr^+(\co{sub}),\ \clr^{\pm}(\co{base}),\ \clr^{\pm}(\co{zero}).
\]

\hd{Readout.}
The readout matrix has one column for each of the 128 symbols $k=0,\dots,127$, with the logits
\[
\ell_0=2^{49}\,\co{mask},\qquad \ell_k=2k\,\co v-k^2\,\co{one}\quad(1\le k\le127),
\]
and the token of row $j$ is the symbol with the largest logit; symbol $0$ is the empty string. The token embedding of the ASCII code $c$ is the vector with $\co v=c$, and the position embedding of row $j$ is given in Table~\ref{tab:coord}. In the second network the mask logit is $2^{52}$.

\subsection{The uniform head and the order of operations}\label{sec:uniform}
In both heads the query and key matrices are zero. All scores are $0$, so the attention weights are equal, and the head outputs the average over all tokens of the projected values. The construction turns this average into a sum: the output matrix stored in the weights is $O=N\,\Omega$, where the entries of $\Omega$ are $0$ or $1$ (a single entry $1$ in each row of the used columns). With $V$ the matrix of the value columns, the head adds to \emph{every} row the vector
\begin{equation}\label{eq:head}
\Big(\sum_{j=0}^{N-1}h_jV\Big)\cdot\big(O/N\big)=\Big(\sum_{j=0}^{N-1}h_jV\Big)\,\Omega,
\end{equation}
and the evaluation is done in exactly this order. In the reference code the softmax weights are $\exp(0)=1$, their sum is $N$, the numerator is $\sum_jh_jV$, and the numerator is multiplied by the matrix $O$ divided by the sum. In the C runner the V-projections are summed in token order and multiplied by $O/N$. Because $O=N\Omega$ and $N<2^{53}$, the quotient $O/N$ is $\Omega$ exactly in binary floating point.

The order matters. Dividing the attention weights first gives the same formula on paper, with the weights $1/N$ and then $O$, but $1/N$ is not representable for most $N$, so the product is no longer exact. For example, for the $N=248{,}439$ tokens of the first network, the value $y=3$ in one row and zeros elsewhere gives $N\cdot\mathrm{fl}(\mathrm{fl}(1/N)\cdot3)=3.0000000000000004$ in double precision, and not $3$. Such an error in a coordinate can change a later branch, because the ReLU units test whole numbers. With the weights divided first, the two-character maze \code{SG} gives a wrong answer (the command \code{python tests/plain.py -{}-normalize-first -{}-cap 240 SG} of the test folder runs this variant). The evaluation order of \eqref{eq:head} is therefore part of the definition of the network.

\subsection{Halting and the loop count}
The runner applies the block repeatedly until a pass leaves the whole state bitwise unchanged, and counts the passes, the last unchanged pass included. The pass that executes $\mathrm{HLT}$ sets the halt flag. The next pass changes nothing and confirms the end. The readout is taken from the final state.

\section{The correctness of one pass}\label{sec:proof}

This section proves from the formulas of Section~\ref{sec:block} that one pass of the block executes one instruction. The statement has three parts: a proposition in exact arithmetic, a proposition that the same holds in double precision if the whole numbers involved are small enough, and a corollary about the loop count and the readout. What is not covered is listed in Remark~\ref{rem:notproved}.

\subsection{Assumptions and statements}
Let $B,R$ be the constants of the network, $n_P$ the number of instructions and $M$ the memory size. We use the condition

\begin{itemize}
\item[(C)] $n_P\le B$, $R+2\le B$ and $M\le R$.
\end{itemize}
It holds for both networks ($B=2^{40}$, $R=2^{20}$, $n_P=8{,}426$, $M=248{,}438$, and $B=2^{43}$, $R=2^{23}$, $n_P=509$, $M=3{,}528{,}264$). A machine state $s$ is \emph{admissible} if
\begin{itemize}
\item[(D1)] $\mathrm{mem}_0=0$ and $|\mathrm{mem}_j|<B$ for all $j$,
\item[(D2)] $|a|<B$ and $|x|<B$,
\item[(D3)] $0\le\mathrm{pc}<n_P$.
\end{itemize}
The assumptions on a state are used in the proof; the block itself checks none of them.

\begin{proposition}[one pass, exact arithmetic]\label{prop:pass}
Assume (C). Let $s$ be an admissible state for which $\mathrm{step}(s)$ is defined. Then $\mathrm{step}(s)$ is admissible, and one pass of the block maps $E(s)$ to $E(\mathrm{step}(s))$, computed with exact real arithmetic.
\end{proposition}

The condition ``$\mathrm{step}(s)$ is defined'' contains the address condition $1\le\varepsilon\le M$, the bound $|a|<B$ after the step and $0\le\mathrm{pc}<n_P$ after the step. For a halted state it is empty.

\begin{proposition}[one pass, double precision]\label{prop:float}
Assume (C) and
\begin{itemize}
\item[(F)] $4F\,n_P^2+8B<2^{53}$ with $F=\max\{R,\,B/R,\,n_P\}$, $\ 2^{9}B\le2^{53}$ and $N<2^{53}$.
\end{itemize}
Let $s$ be as in Proposition~\ref{prop:pass}. Then every dot product in the computation of the block on $E(s)$ has only integer terms whose absolute values sum to less than $2^{53}$. Hence the computation in IEEE double precision, with any order of summation and with or without fused multiply-add, and with the heads evaluated as in \eqref{eq:head}, returns $E(\mathrm{step}(s))$ exactly.
\end{proposition}

Condition (F) holds for the first network, where $F=2^{20}$, $4F\,n_P^2<2^{22}\cdot2^{28}=2^{50}$, $8B=2^{43}$ and $2^9B=2^{49}$, and for the second network, where $F=2^{23}$, $4F\,n_P^2<2^{25}\cdot2^{18}=2^{43}$, $8B=2^{46}$ and $2^{9}B=2^{52}$.

\begin{corollary}[runs]\label{cor:run}
Assume (C) and (F), and let the heads be evaluated as in~\eqref{eq:head}. Let $s_0$ be the initial state of a prompt and $s_{t+1}=\mathrm{step}(s_t)$, all steps defined, and let $T\ge1$ be the first index with $s_T$ halted. Assume $s_{t+1}\ne s_t$ for $t<T$, that is, no instruction before the halt jumps to itself. Then, if no coordinate is a negative zero (Remark~\ref{rem:notproved}), the runner stops after exactly $T+1$ passes, and its final state is $E(s_T)$. If in addition every cell of the output range holds a value in $[0,127]$ in $s_T$, then the text read from the final tokens is the readout of $s_T$.
\end{corollary}

The number $T$ is the number of executed instructions, the halt instruction included, and $T+1$ is the loop count of Section~\ref{sec:tests}.

\subsection{Three tools}
\begin{lemma}[units]\label{lem:units}
Let $s,b$ be real numbers.
\begin{enumerate}
\item[(i)] $\relu(s)-\relu(-s)=s$; hence $\pair_0(s\mapsto w)$ adds $s\,w$.
\item[(ii)] If $b\le-|s|$, then $\pair_b(s\mapsto w)$ adds $0$.
\item[(iii)] If $c\ge0$, then $\clr^+(c)$ adds $-c$ to the coordinate $c$. The units $\clr^{\pm}(c)$ add $-c$ for every $c$.
\item[(iv)] For an integer $z$, $\tent(z)=\relu(z+1)-2\relu(z)+\relu(z-1)$ equals $1$ for $z=0$ and $0$ otherwise.
\item[(v)] For an integer $a$: $\relu(1-a)-2\relu(-a)+\relu(-a-1)=\ind{a=0}$ and $\relu(-a)-\relu(-a-1)=\ind{a<0}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i): one of the two terms is zero. (ii): both arguments $s+b$ and $-s+b$ are at most $0$. (iii) follows from (i). (iv): for $z\ge1$ all three terms are linear, $(z+1)-2z+(z-1)=0$; for $z\le-1$ all are $0$; for $z=0$ the value is $1$. (v): the first is $\tent(-a)$; for the second, $a\ge0$ gives $0$ and $a=-m<0$ gives $m-(m-1)=1$.
\end{proof}

Lemma~\ref{lem:units}(i) and (ii) give the rule for gates: if $|s|\le G$ and the bias form $b\in\{0\}\cup(-\infty,-G]$ is $0$ exactly when the intended condition holds, then the pair adds $s\,w$ under the condition and nothing otherwise. All bias forms of the block have this shape, with flags in $\{0,1\}$.

\begin{lemma}[fetch]\label{lem:fetch}
Let $f_0,\dots,f_{n-1}$ be vectors, $f_{-1}=f_{-2}=0$, and $t\in\{0,\dots,n-1\}$ an integer. Then $\sum_{i=0}^{n-1}\relu(t+1-i)\,(f_i-2f_{i-1}+f_{i-2})=f_t$.
\end{lemma}
\begin{proof}
Only the terms $i\le t$ are nonzero, with coefficient $t+1-i$. The coefficient of $f_m$ is $(t+1-m)-2(t-m)+(t-1-m)=0$ for $m\le t-2$ (and for $m<0$ nothing occurs), it is $2-2=0$ for $m=t-1$, and $1$ for $m=t$.
\end{proof}

\begin{lemma}[broadcast]\label{lem:bcast}
Let $c$ be a column of $V$ such that $h_jV_{\cdot c}\ne0$ for at most one row $j_0$. Then head~\eqref{eq:head} adds $h_{j_0}V_{\cdot c}$ to the output coordinate of column $c$ in every row, and adds nothing to any other coordinate because of this column.
\end{lemma}
\begin{proof}
The sum over $j$ has a single nonzero term, so it is exact in every order, and $O/N=\Omega$ has a single entry $1$ in the row of $c$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:pass}}
Let $s$ be admissible with $\mathrm{step}(s)$ defined, $i=\mathrm{pc}$ and $I_i=(\mathrm{op},k,\iota)$. If $s$ is halted, put $f:=0$ and $\kappa=\iota=\sigma:=0$, where $\kappa$ is the operand address, $\iota$ the index flag and $\sigma$ the store flag of the instruction. Otherwise let $f:=f_i$, let $\kappa=k$ if $\mathrm{op}$ is a memory instruction and $\kappa=0$ if not, and $\sigma=\ind{\mathrm{op}=\mathrm{STA}}$. The effective address is $\varepsilon=\kappa+\iota x$, and $1\le\varepsilon\le M$ if $\mathrm{op}$ is a memory instruction. Coordinates not mentioned are $0$. Rows $j\ge1$ are the memory rows.

\emph{Sublayer 1.} In row $0$, $\co{cpu}=1$ and $\co{halt}\in\{0,1\}$. If the state is not halted, the input of the fetch unit $i'$ is $\mathrm{pc}+1-i'$, an integer; Lemma~\ref{lem:fetch} with $n=n_P$ and $t=\mathrm{pc}$ shows that the $n_P$ fetch units add $f_i$ to row $0$. If the state is halted, the input of every unit is $\mathrm{pc}+1-i'-n_P\le0$ because $\mathrm{pc}\le n_P-1$, and nothing is added, which is the case $f=0$. In a memory row, $\co{cpu}=\co{pc}=\co{halt}=\co a=0$, so all inputs are $0$ and nothing is added. The last three units act on the old accumulator $a$ in row $0$; by Lemma~\ref{lem:units}(v) they set $\co{zero}=\ind{a=0}$ and $\co{neg}=\ind{a<0}$. After sublayer 1, row $0$ has $\co{pc}=\mathrm{pc}+f_{\co{pc}}$, $\co{halt}=\mathrm{halted}+f_{\co{halt}}$, the fields of $f$, and $\co{zero},\co{neg}$ as stated, and the memory rows are unchanged.

\emph{Head 1.} The columns of $V$ read $\co{base},\co{idx},\co x,\co a,\co{store}$, which are $0$ in the memory rows, so Lemma~\ref{lem:bcast} applies. With $\co{base}=\kappa$, $\co{idx}=\iota$ and $\co{store}=-\sigma$ in row $0$, every row receives $-\kappa+2B\iota$ in $\co{base}$, $-\kappa-x-2B\iota$ in $\co{idx}$, $a$ in $\co{data}$ and $\sigma$ in $\co{store}$. The rows are now:
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{l|l|l}
 & row $0$ & row $j\ge1$\\\hline
$\co{base}$ & $2B\iota$ & $-\kappa+2B\iota$\\
$\co{idx}$ & $\iota-\kappa-x-2B\iota$ & $-\kappa-x-2B\iota$\\
$\co{data}$ & $a$ & $a$\\
$\co{store}$ & $0$ & $\sigma$
\end{tabular}
\end{center}

\emph{Sublayer 2, memory rows.} In a memory row, $\co{jn}=\co{jz}=\co{hi}=\co{lo}=\co{reset}=\co{tax}=\co{txa}=\co{neg}=\co{zero}=\co a=\co x=0$. The inputs of the units (a) to (g) are then at most $0$ (they are $-B$, $-B$, $0$, $0$, $-B$, $-2B$, $-B$ for the first unit of each pair), so these units add nothing. The clearing units (h) remove $\co{base}$ and $\co{idx}$.

\emph{Sublayer 2, row 0.} By Lemma~\ref{lem:units}, using $|\co{jn}|,|\co{jz}|<n_P\le B$, $|a|<B$, $|a-x|<2B$, $\co{lo}\ge0$ and flags in $\{0,1\}$:
(a) adds $\ind{a<0}\,\co{jn}$ and (b) adds $\ind{a=0}\,\co{jz}$ to $\co{pc}$; (c) adds $R\,\co{hi}$ to $\co a$ and removes $\co{hi}$; (d) adds $\co{lo}$ to $\co a$ and removes $\co{lo}$; (e) subtracts $\co{reset}\cdot a$ from $\co a$; (f) adds $\co{tax}\cdot(a-x)$ to $\co x$; (g) adds $\co{txa}\cdot x$ to $\co a$; (h) removes $\co{reset},\co{tax},\co{txa},\co{neg},\co{zero}$ (nonnegative) and $\co{base},\co{idx},\co{jn},\co{jz}$. Consequently, in row $0$:
\begin{align*}
\co{pc}&=\mathrm{pc}+f_{\co{pc}}+\ind{a<0}\,\co{jn}+\ind{a=0}\,\co{jz},\\
\co a&=(1-\co{reset})\,a+R\,\co{hi}+\co{lo}+\co{txa}\,x\ =:\ a_1,\qquad \co x=x+\co{tax}\,(a-x),
\end{align*}
with the fields of $f$ in these formulas. We compare with $\mathrm{step}$. For $\mathrm{JMP}$, $f_{\co{pc}}=k-i$, so $\co{pc}=k$. For $\mathrm{JN}$, $f_{\co{pc}}=1$ and $\co{jn}=k-i-1$, so $\co{pc}=k$ if $a<0$ and $i+1$ otherwise; the same holds for $\mathrm{JZ}$ with $a=0$. For $\mathrm{HLT}$, $f_{\co{pc}}=0$, so $\co{pc}=i$, and $\co{halt}=1$. For all other instructions $\co{pc}=i+1$. For the halted state nothing changes. As to the accumulator: for $\mathrm{LDI}$, $\co{reset}=1$ and $R\,\co{hi}+\co{lo}=k$, so $a_1=k$; for $\mathrm{ADI}$, $a_1=a+k$; for $\mathrm{LDA}$, $a_1=0$; for $\mathrm{TXA}$, $a_1=x$; for every other instruction $a_1=a$. The register $\co x$ becomes $a$ for $\mathrm{TAX}$ and stays $x$ otherwise.

\emph{Sublayer 2, the marker (i).} The two hit functions are $\tent(z_1)+\tent(z_2)$ with $z_1=\co{base}+\co p$ and $z_2=\co{idx}+\co p+2B$, read after head 1. Using the table above:
\begin{itemize}
\item memory row $j$: $z_1=j-\kappa+2B\iota$ and $z_2=j-\kappa-x+2B(1-\iota)$;
\item row $0$ ($\co p=-1$): $z_1=2B\iota-1$ and $z_2=\iota-\kappa-x-2B\iota+2B-1$.
\end{itemize}
Let $\iota=0$. Then $z_1=j-\kappa$ in a memory row, and $z_2\ge1-R-(B-1)+2B\ge2$. In row $0$, $z_1=-1$ and $z_2=2B-1-\kappa-x\ge B-R\ge2$. Let $\iota=1$. Then $z_1=j-\kappa+2B\ge2$ and $z_2=j-\varepsilon$ in a memory row; in row $0$, $z_1=2B-1\ge2$ and $z_2=-\varepsilon$. Since $\tent$ vanishes on integers other than $0$, Lemma~\ref{lem:units}(iv) gives a marker $\co{neg}=\ind{j=\varepsilon}$ in memory row $j$ if $\mathrm{op}$ is a memory instruction, and $\co{neg}=0$ in every row otherwise (for a non-memory instruction $\kappa=0$, so $z_1=j\ge1$ in the memory rows). In row $0$ the marker is $0$ because $\varepsilon\ne0$ if the instruction is a memory instruction. This uses that $\co{neg}$ was cleared by (h) and that all units read the input of the sublayer. So after sublayer 2 the memory rows have $\co{neg}=\ind{j=\varepsilon}$, $\co{store}=\sigma$, $\co{data}=a$, $\co{base}=\co{idx}=0$, and row $0$ has $\co{neg}=\co{zero}=\co{base}=\co{idx}=0$, $\co{store}=0$, $\co{data}=a$.

\emph{Sublayer 3.} In a memory row, unit (a) has bias $B(\co{neg}-\co{store}-1)$, which is $0$ if $\co{neg}=1$ and $\co{store}=0$ and at most $-B$ otherwise. By Lemma~\ref{lem:units}, it adds $\mathrm{mem}_j$ to $\co{zero}$ if $j=\varepsilon$ and $\mathrm{op}\ne\mathrm{STA}$, and nothing otherwise, since $|\mathrm{mem}_j|<B$. Unit (b) has bias $2B(\co{neg}+\co{store}-2)$, which is $0$ if $\co{neg}=\co{store}=1$, that is, if $j=\varepsilon$ and $\mathrm{op}=\mathrm{STA}$, and at most $-2B$ otherwise; since $|a-\mathrm{mem}_j|<2B$ it sets $\co v=a$ in the first case and changes nothing in the second. Row $0$ has $\co{neg}=\co{store}=0$, so nothing is added there. Finally (c) clears $\co{neg},\co{store},\co{data}$. So $\mathrm{STA}$ writes $a$ into $\mathrm{mem}_\varepsilon$, as in $\mathrm{step}$, and $\co{zero}$ is $0$ in every row except the row $j=\varepsilon$ of an $\mathrm{LDA}$, $\mathrm{ADD}$ or $\mathrm{SUB}$, where it is $\mathrm{mem}_\varepsilon$.

\emph{Sublayer 4.} By Lemma~\ref{lem:bcast}, every row receives $r=\sum_j\co{zero}_j$ in $\co{base}$, and $r=\mathrm{mem}_\varepsilon$ for $\mathrm{LDA}$, $\mathrm{ADD}$, $\mathrm{SUB}$ and $r=0$ otherwise. In row $0$, $\co{cpu}=1$, so the first unit adds $r$ to $\co a$, and the second adds $-2r\,\co{sub}$; in the memory rows $\co{cpu}=\co{sub}=0$, the biases are $-B$ and $|r|<B$, so nothing is added. The clearing units remove $\co{sub},\co{base},\co{zero}$. The final accumulator is $a_1+r-2r\,\co{sub}$. For $\mathrm{LDA}$ it is $0+r=\mathrm{mem}_\varepsilon$; for $\mathrm{ADD}$, $a+r$; for $\mathrm{SUB}$, $a-r$; for every other instruction $r=0$ and it is $a_1$, as in $\mathrm{step}$.

All transient coordinates are $0$ at the end, the constant coordinates are unchanged, and the processor and memory coordinates equal those of $\mathrm{step}(s)$. The new state is admissible: $|a|<B$ and $0\le\mathrm{pc}<n_P$ because the step is defined, $x$ is $x$ or the old $a$, and a stored value is the old $a$. \qed

\subsection{Proof of Proposition~\ref{prop:float}}
Every coordinate and every weight is an integer. It suffices to show that for each dot product the sum of the absolute values of its terms, each a product of two integers, is below $2^{53}$: then every term and every partial sum, in any order of summation, is an integer of absolute value below $2^{53}$ and is represented exactly, and fused multiply-add changes nothing. We bound these sums.

\emph{Sublayer 1.} The input of fetch unit $i'$ has at most three terms of size at most $n_P$, $n_P$ and $n_P$, so it is an exact integer of absolute value at most $3n_P$, and the hidden value is at most $\mathrm{pc}+1\le n_P$. Every entry of $f_i$ has absolute value at most $F$: $\co{base},\co{lo}\le R$, $|\co{hi}|\le B/R$, and $\co{pc},\co{jn},\co{jz}$ are at most $n_P$ in absolute value. So the entries of $f_i-2f_{i-1}+f_{i-2}$ are at most $4F$ in absolute value, and every output coordinate gets at most $n_P$ terms of size at most $4F\,n_P$, plus the three test units, whose hidden values are at most $B$ and whose output coefficients are at most $2$ in absolute value. The sum is at most $4F\,n_P^2+5B$.

\emph{Heads.} In each head, every column of $V$ has one nonzero term (in row $0$, or in the marked row), so the sum over the tokens is exact in any order, with absolute value at most $4B$. The matrix $O/N=\Omega$ is exact. Hence the added values are at most $4B$ in absolute value.

\emph{Sublayers 2 to 4.} Before sublayer 2 (after head 1), every coordinate has absolute value at most $4B$ (the largest are $\co{idx}$, at most $3B+R\le4B$, and $\co{base}$, at most $2B+R$). Each unit has at most four nonzero coefficients besides the bias, and one checks from the listing that the terms of the input of every unit of sublayer 2 sum to at most $7B$ in absolute value (unit (f) has $|\co a|+|\co x|+2B+2B\le6B$; the second hit unit has $|\co{idx}|+\co p+2B+1\le5B+2R+1\le7B$, using $M\le R$ and $R+2\le B$). Its hidden value is then at most $7B$, the output coefficients are at most $2$ in absolute value, except the unit (c), whose hidden value is at most $B/R$ and whose coefficient is $R$. With at most $32$ units the sum for every output coordinate is at most $448B$. In sublayer 3 the terms of the inputs sum to at most $10B$ (unit (b): $|\co{data}|+|\co v|+2B+2B+4B$), the coefficients are $\pm1$, and there are $8$ units: at most $80B$. In sublayer 4 the inputs sum to at most $3B$, coefficients are at most $2$, and there are $9$ units: at most $54B$. All are below $2^9B\le2^{53}$. The bounds for sublayers 3 and 4 use that, by the proof of Proposition~\ref{prop:pass}, $\co a$, $\co{data}$ and $\co v$ are below $B$ in absolute value after sublayer 2, and so is $\co{base}$ after the second head. With (F) all bounds are below $2^{53}$.

The attention weights in the reference code are $\exp(0)=1$, which is exact, and their sum is $N<2^{53}$. The division $O/N$ of the integer $N\Omega_{ij}$ by $N$ is exact. Comparisons and $\relu$ are exact. Under the evaluation \eqref{eq:head} the computed block is therefore the exact block, and Proposition~\ref{prop:pass} gives the claim. \qed

\subsection{Proof of Corollary~\ref{cor:run}}
The encoding $E$ is injective on admissible states. The initial state is admissible, and by Proposition~\ref{prop:pass} so is every $s_t$. By Propositions~\ref{prop:pass} and~\ref{prop:float} the passes $1,\dots,T$ produce $E(s_1),\dots,E(s_T)$. Since $s_{t+1}\ne s_t$ for $t<T$, none of these passes leaves the state unchanged. The state $s_T$ is halted and $\mathrm{step}(s_T)=s_T$, so pass $T+1$ returns the same state, and the runner stops after $T+1$ passes.

For the readout, take a row $j$ of the output range, where $\co{mask}=0$. If $\co v=0$, then $\ell_0=0>\ell_k=-k^2$ for $k\ge1$, and the token is empty. If $1\le\co v\le127$, then $\ell_k=\co v^2-(\co v-k)^2$ for $k\ge1$ is largest exactly for $k=\co v>0=\ell_0$. Every other row, including row $0$, has $\co{mask}=1$ and $|\co v|<B$, so $\ell_0=2^{49}$ (in the second network $2^{52}$) exceeds $\ell_k\le254B$, which is below $2^{48}$ (resp.\ $2^{51}$). These tokens are empty. The decoded text is the concatenation of $\mathrm{chr}(\co v)$ over the output range, skipping zeros. \qed

\begin{remark}[not covered]\label{rem:notproved}
The propositions describe one pass of the block for an admissible state. They do not say that the compiled programs stay inside the admissible states for every prompt: that all addresses of memory instructions are in $[1,M]$, that $|a|<B$ throughout, and that $\mathrm{pc}$ stays in range. They do not prove that the compiler preserves the meaning of the programs, or that a routine is correct on every input of its format. The evidence for the compiled programs is the test runs of Section~\ref{sec:tests}. The runner of the tests computes the block with sparse matrices, with an integer mode whose every sum is guarded by an absolute-sum bound of $2^{53}$ and, if a guard fails, with the general double-precision path; this is the same function when the bounds of Proposition~\ref{prop:float} hold. It stops when the whole state is bitwise equal before and after a pass, which is the same as equality of the numbers as long as no coordinate is the negative zero; the proof does not treat negative zeros.
\end{remark}

\section{From program to weights}\label{sec:compile}

The weights are produced in three steps: a compiler turns a program in a small Python-like language into a sequence of instructions, a linker joins the ten routines and a dispatcher into one program, and a builder writes the matrices of Section~\ref{sec:block} for this program.

\subsection{The compiler}
The source language is the subset of Python that the \code{ast} module parses into the following forms. All variables are global and integer valued and start at zero. The declaration \code{array(n)} gives an array of $n$ cells and \code{alias(a,k)} a second name for the cells of an array from offset $k$. The prompt is the array \code{text}, with \code{text[0]} in the first memory cell. A procedure has no arguments and works on the globals; \code{jump(f)} is a tail transfer to $f$ and \code{halt()} stops. Expressions are sums and differences of variables, array elements and integer literals. A string constant denotes the sum of its character codes (so \code{'a'} is $97$ and a task name is a checksum). Statements are assignments, \code{if}/\code{elif}/\code{else}, \code{while}, \code{break}, \code{continue} and procedure calls. Comparisons and the operators \code{and}, \code{or}, \code{not} are allowed in conditions only.

The code generator follows the accumulator discipline of Section~\ref{sec:machine}.
\begin{itemize}
\item A literal becomes $\mathrm{LDI}$ or $\mathrm{ADI}$; a variable or a constant array index becomes a memory instruction with a fixed address; a sum $u\pm v$ evaluates $u$ into the accumulator and then uses $\mathrm{ADD}$ or $\mathrm{SUB}$ with the memory operand of $v$, or with a temporary cell (one for each nesting depth) if $v$ is not a name or element.
\item A variable index is evaluated into the accumulator and moved to the index register by $\mathrm{TAX}$; the array element is then the indexed instruction whose argument is the base of the array.
\item A comparison subtracts its operands and branches with $\mathrm{JZ}$ (equality) or $\mathrm{JN}$ (order), with a $\mathrm{JMP}$ where the other branch is needed; \code{and} and \code{or} are compiled by short-circuit jumps.
\item A procedure that is called from one site is entered by $\mathrm{JMP}$ and left by a jump to that site. A procedure called from several sites gets a return number stored in a cell before the jump, and its exit is a chain that loads the number, subtracts $1$ repeatedly and leaves by $\mathrm{JZ}$ at the matching site.
\end{itemize}
An optimizer then repeats until nothing changes: it follows chains of unconditional jumps, removes unreachable code after $\mathrm{JMP}$ and $\mathrm{HLT}$, removes a load of a value that the accumulator already holds or that the next load overwrites, and replaces a load of the index register's value by $\mathrm{TXA}$.

\subsection{The linker}
The ten programs are joined by \code{link.py}. Every name \code{x} in the routine \code{m} becomes \code{m\_\_x}, except the reserved names \code{text}, \code{out}, \code{array}, \code{alias}, \code{jump} and \code{halt}. A few variables are shared by several routines (a text position, a number being read, and the position in the output) under a common prefix, and the decimal number scanner and the writer of a comma and a space, which occur in several routines in identical form, are replaced by one shared procedure each after the linker has checked that the replaced statements are identical. The top-level statements of a routine become the body of its \code{main} procedure. The arrays of a routine are laid out one after another in one work array shared by all routines, with offset zero for the first array of every routine, because only one routine runs on a prompt; the output arrays are merged in the same way, with the width of the largest. The data memory is therefore the maximum over the routines and not the sum.

A dispatcher is placed first. It looks at the first characters of the prompt and jumps to a routine: \code{So} with \code{text[6]} equal to \code{T} to the Tower of Hanoi, other \code{So} to Sudoku; a blank, \code{\#}, \code{S} or \code{G} to the maze; \code{I} followed by \code{n} to Web of Lies, other \code{I} to PlanBench; \code{D} to SATLIB; \code{C} to Dyck languages; \code{A} to Shuffled Objects; \code{(}, \code{T}, \code{F} or \code{no} to Boolean Expressions; anything else to CLRS-Text. This recognizes the prompt formats of the tests and is not a general classifier, and a prompt of another wording may be sent to the wrong routine.

The memory layout is as follows. The prompt occupies the cells $1,2,\dots$ up to its length. The largest input limit of all routines but SATLIB is $32{,}768$ (Table~\ref{tab:limits}), so the linker reserves the cell $32{,}769$ as a terminator and places the output array from cell $32{,}770$. Only SATLIB prompts, with up to $126{,}000$ characters, extend into the output array; the SATLIB routine reads the whole formula before it writes any output and then zeroes the contiguous remainder of the prompt in the output array before the first output character. The program is declared with the input limit $126{,}000$, the largest of all routines, and with $M=248{,}438$ cells.

\subsection{Tables and sizes}
The builder writes, for the program and $M$, the token table ($128\times23$, the symbol $c$ has $\co v=c$), the position table ($N\times23$, Table~\ref{tab:coord}), the readout matrix ($23\times128$), and the four sublayers of Section~\ref{sec:block}, with $n_P+3$ hidden units in the fetch layer. The weights are stored as a NumPy archive. The position table dominates the size, since it has $23N$ entries; of these, $3(N-1-w)+2w+4$ are nonzero, where $w$ is the width of the output array ($w=181{,}000$ in the first network, set by the Tower of Hanoi, and $w=864{,}016$ in the second).

\begin{table}[ht]
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{l|r|r}
& First network & GraphWalks network\\\hline
Instructions in the program & 8,426 & 509\\
Tokens & 248,439 & 3,528,265\\
Numbers per token & 23 & 23\\
MLP widths & 8,429, 32, 8, 9 & 512, 32, 8, 9\\
Weights of the block (nonzero) & 390,310 (62,222) & 26,128 (3,916)\\
Position table (nonzero) & 5,714,097 (564,318) & 81,150,095 (9,720,780)\\
Token and readout tables (nonzero) & 5,888 (382) & 5,888 (382)\\
All weights (nonzero) & 6,110,295 (626,922) & 81,182,111 (9,725,078)\\
Declared input limit in characters & 126,000 & 1,800,000
\end{tabular}
\caption{Sizes of the two networks.}\label{tab:sizes}
\end{table}

The entries of Table~\ref{tab:sizes} follow from the formulas of Section~\ref{sec:block}. The block has $46(W+49)+322$ weights, where $W=n_P+3$ is the width of the fetch layer: the fetch layer has $2\cdot23\,W$, the other three MLPs $2\cdot23\cdot(32+8+9)$, the first head $230$ (the $Q$ and $K$ columns of 23 zeros each, $V$ with four columns and $O$ with four rows) and the second $92$. This gives $390{,}310$ for $W=8{,}429$ and $26{,}128$ for $W=512$. The position table has $23N$ entries, and the token and readout tables $2\cdot23\cdot128=5{,}888$, of which $127+1+254=382$ are nonzero. The nonzero counts of the block come from the written weights.

\subsection{The GraphWalks network}
The second network is built from a single routine of 509 instructions by the same compiler. Its block has the formulas of Section~\ref{sec:block}; it differs in the constants, $B=2^{43}$, $R=2^{23}$, a limit of $2^{16}$ instructions, and the mask logit $2^{52}$ of the readout, and the builder additionally checks that the absolute sum of the fetch layer stays below $2^{53}$. The conditions (C) and (F) of Section~\ref{sec:proof} hold for it. It has no dispatcher. The declared input limit is $1{,}800{,}000$ characters and the memory has $M=3{,}528{,}264$ cells. The weight file has 650 MB.

\subsection{The runners}
The counts of Section~\ref{sec:tests} were obtained with \code{fwd.py} and \code{fwd.c}. The C code receives the weight matrices and the state and nothing else. It computes the block with sparse matrices, prefix sums over the fetch units (which differ in one coefficient) and bounds that skip unchanged rows. In its integer mode, every sum is guarded by a bound of $2^{53}$ on the sum of the absolute values of its terms, and the pass is recomputed in a general double-precision path if a guard fails. The uniform head is evaluated as in \eqref{eq:head}. A second, independent implementation in NumPy, \code{plain.py}, has none of the shortcuts. Its text and its loop counts agree with the C runner on its six short prompts, and on three longer development prompts (a maze, a plan and a formula) they agree with a separate NumPy calculation in the same file that works on intervals of positions. The runners do not check the declared input limits of a routine: \code{run\_bench.py} and \code{run\_test.py} accept ASCII prompts without NUL up to the token count minus one, and \code{plain.py} also enforces the declared input limit of the network.

\section{The programs}\label{sec:programs}

Each routine expects the ASCII prompt format that the test scripts use for its task, and has its own input limit, in characters of the prompt (Table~\ref{tab:limits}). The routines are ordinary algorithms written in the language of Section~\ref{sec:compile}. They produce the final answer only, and they need not follow the algorithm that a benchmark names.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{l|l|r}
Routine & Task & Input limit\\\hline
\code{sudoku} & Sudoku-Extreme & 7,000\\
\code{maze} & Maze-Hard, $30\times30$ & 16,512\\
\code{satlib} & SATLIB, random 3-SAT & 126,000\\
\code{planbench} & PlanBench, plan generation & 7,000\\
\code{hanoi} & Tower of Hanoi & 7,000\\
\code{boolean\_expressions} & BIG-Bench Hard & 7,000\\
\code{dyck\_languages} & BIG-Bench Hard & 7,000\\
\code{web\_of\_lies} & BIG-Bench Extra Hard & 7,000\\
\code{shuffled\_objects} & BIG-Bench Extra Hard & 32,768\\
\code{clrs} & CLRS-Text, 30 tasks & 24,576
\end{tabular}
\caption{The ten routines of the first network and their input limits.}\label{tab:limits}
\end{table}

\hd{Sudoku.}
The prompt is a fixed line, \code{Solve this Sudoku:}, and nine rows of nine digits, with \code{0} for an empty cell. The routine treats the puzzle as an exact cover problem with $324$ constraints (each cell, and each digit in each row, column and box) and $729$ candidates, each of which lies in four constraints. It keeps for every constraint the number of live candidates. The given digits are assigned first. The loop then propagates every constraint with exactly one live candidate; if none is pending, it branches on a constraint with the fewest live candidates, scanning until a constraint with two is found. A conflict, which is a constraint without live candidate, undoes the assignments back to the last branch from a trail and removes the candidate that was tried there. When $81$ candidates are chosen, the digits are written as nine rows.

\hd{Maze.}
The prompt is the grid of 30 lines. The routine copies it to the output, finds \code{S} and \code{G} and the line length, and runs a breadth-first search over the offsets in the text, trying the neighbours in the order below, left, right, above, with the newline characters acting as walls. It marks the cells of the path from \code{G} back to \code{S} with \code{o}.

\hd{SATLIB.}
The prompt is a sentence of ours, which breaks off before the formula, and then the DIMACS header and the clauses. The routine reads the numbers, drops repeated literals in a clause, and stores for each clause of length at least two two watched literals in lists. It runs the DPLL procedure with unit propagation through the watch lists, chronological backtracking, in which the last decision is flipped and then forced, and a choice of the next variable by a score that starts with the number of occurrences and is increased for the variables of a conflicting clause. The first polarity tried for a variable is the more frequent one (the positive one on a tie). The arrays allow at most $60$ variables. The output is \code{SAT} with one literal per variable in order, or \code{UNSAT}.

\hd{PlanBench.}
The routine reads only the final statement of the prompt, with the initial state and the goal, and retains pointers to the names. For Blocksworld and Mystery Blocksworld it first takes every tower apart, one block at a time from the top, with the actions \code{unstack} and \code{put down} (in the Mystery variant \code{feast} and \code{succumb}), and then builds the goal towers from the bottom, with \code{pick up} and \code{stack} (\code{attack} and \code{overcome}). The plan is legal and reaches the goal but is not the shortest. For Logistics it delivers each package in turn with \code{load}, \code{unload}, \code{drive} and \code{fly} actions: by the truck of its city to the airport, by the plane to the airport of the destination city if that is another city, and by the truck of that city to the destination. The plan ends with the line \code{[PLAN END]}.

\hd{Tower of Hanoi.}
The prompt names the number of disks, read as one or two digits. The routine runs the recursion with explicit frames of source, target and unused peg, in the order of an in-order traversal, and writes each move as \code{[disk, from, to]} in a bracketed list. It makes the minimum number of $2^n-1$ moves. The output array of $181{,}000$ cells holds the $16{,}383$ moves of $14$ disks ($180{,}244$ characters); the moves of $15$ disks would need about $360{,}000$.

\hd{Boolean Expressions.}
One left-to-right pass with an explicit stack. Per open group it keeps the disjunction of the finished terms, the conjunction of the factors of the current term and the parity of pending negations, reading the keywords by their first letter and skipping the rest of the word. The output is \code{True} or \code{False}. The stack holds up to $2{,}000$ open groups.

\hd{Dyck Languages.}
The routine pushes the closing bracket for every opening bracket of the sequence and pops for every closing bracket, and then writes the remaining stack from the top, separated by blanks. The stack holds up to $2{,}000$ symbols. It does not check that brackets match.

\hd{Web of Lies.}
The prompt describes persons who tell the truth or lie, statements of the form that one person says another lies or tells the truth, counting statements about three persons, and persons named by the location where they are, and then asks for three persons. The routine parses these sentences and merges persons into classes of equal or opposite truth value with signed indices; the counting statements are kept as constraints on four places. For each question it searches exactly, by backtracking with propagation and a trail, for a consistent assignment in which the person tells the truth and for one in which the person lies. It writes \code{yes} if only the first exists, \code{no} if only the second exists and \code{unknown} otherwise, separated by a comma and a space.

\hd{Shuffled Objects.}
The prompt lists seven people with their initial objects, a sequence of swaps, including swaps given by reference to a numbered earlier action, and answer options. The routine follows the initial object of each person through the swaps, takes the final object of the person asked about, and writes the option whose text equals the description of this object.

\hd{CLRS-Text.}
The prompt has the form of the benchmark: the name of the task, a colon, the input and the query. The routine adds the codes of the name, which is distinct among the 30 tasks, reads the numbers (printed with at most three significant digits, possibly negative) and dispatches. The four sorting tasks share one routine, in which indirect quicksort with a median-of-three pivot and stable insertion inside runs produces the order of the keys. Quickselect partitions the index array around its last element. The string tasks run a direct scan (the two matchers) or the row-major table of the longest common subsequence. The two greedy tasks sort and then scan. Kruskal sorts the edges and relabels components. The shortest path, minimum spanning tree and dynamic programming tasks use loops over the matrices. The geometry routines compute the orientation tests with integer instructions and emulate the rounding of products to $53$ binary digits, as their comments state, and use a gift-wrapping walk (Jarvis) or an insertion by angle with a stack (Graham). The routines for the weighted graph tasks convert the printed decimals to integers on a binary grid and contain a routine of their own that rounds sums. The answer is written as a number, a pair, a vector or a matrix in the format of the reference.

\hd{GraphWalks.}
The program of the second network reads a prompt of up to $1.8$ million characters, skips the worked examples, and reads the edge list, where every edge takes $25$ characters with two node identifiers of ten hexadecimal digits. It sorts all occurrences of identifiers by ten stable passes of a radix sort, assigns one number to each identifier, builds the adjacency lists, and runs a breadth-first search from the start node for the given number of rounds. For the parents task the edges are used in the reverse direction, with one round. The answer is written as \code{Final Answer: [...]}, with the nodes first reached in the last round, separated by a comma and a space.

\section{Tests}\label{sec:tests}

\subsection{Protocol}
The protocol was fixed before the test runs, together with the checksums of both weight files. The first network is the file with SHA-256
\begin{center}\small\texttt{9fd9d4cbde3f5a54d3c641fad98598e958f42942cbb05e6cd09913f0432ea744},\end{center}
used for all tasks except GraphWalks, and the GraphWalks network has SHA-256
\begin{center}\small\texttt{50dc5b4c76b2702e6e06935c31678ad91f3e7a1c00c89353a3bcdd3f1e71d03c}.\end{center}
Nothing is trained and nothing was changed after the protocol was fixed. Each item was run once. An item that does not stop or does not fit counts as wrong; the loop limit is $2\cdot10^9$ passes for the benchmarks other than CLRS-Text and $2\cdot10^7$ for CLRS-Text. Every wrong item is kept.
A run that broke for technical reasons was repeated with the same weights: five of the thirteen jobs (CLRS-Text splits 4 and 5 and three parts of the Sudoku file) stopped at the download of the test file, before any item was run, and were repeated with the same weights, reading the same files.

\hd{Development data.} There was no limit on runs on the following data: one shard of the CLRS-Text training split (430,000 items), the training files of Maze-Hard (1,000) and of Sudoku-Extreme (the first 5,000), 300 SATLIB formulas and 285 PlanBench problems drawn with a fixed seed, the three public examples of each BIG-Bench Hard task, the 20 items of the Mini set of each BIG-Bench Extra Hard task, GraphWalks prompts of up to 128K tokens (750), and inputs that we generated. Of the evaluation data, only the columns \code{algo\_name} and \code{length} of the first CLRS-Text test split were read before the runs, to set the largest input sizes; the SATLIB and PlanBench test items were separated by a script and not read.

\hd{Evaluation data.} The benchmark files are not redistributed with this paper. The sources are in the reference list.
\begin{itemize}
\item Sudoku-Extreme \cite{sudoku}: all puzzles of the test file, 422,786, in six parts; every digit of the answer is compared, all 81 of them.
\item Maze-Hard \cite{maze}: the 1,000 test mazes of size $30\times30$, the full grid.
\item SATLIB \cite{satlib}: the sets uf20-91, uf50-218 and uuf50-218, 1,000 formulas each. A fixed seed drew 100 formulas of each set for development; the other 900 of each set are the test. The prompt is our own, in \code{tests/satprompt.txt}; its sentence breaks off before the formula, and the tests were run with it as it is.
\item PlanBench \cite{planbench}: plan generation in the domains Blocksworld, Mystery Blocksworld and Logistics, with 1,285 problems. Of these, 285 were drawn for development in the same way (100, 100 and 85), and the other 1,000 (400, 400 and 200) are the test. The other domains were not run.
\item BIG-Bench Hard \cite{bbh}: Boolean Expressions and Dyck Languages. Each count covers the whole file of 250 items, including the three public examples used during development.
\item BIG-Bench Extra Hard \cite{bbeh}: Web of Lies and Shuffled Objects; each count covers the 180 items that are left without the 20 items of the public Mini set.
\item CLRS-Text \cite{clrs}: all five test splits, 502,800 items of 30 tasks.
\item GraphWalks \cite{graphwalks}: the prompts of 256K to 1M tokens, 200 breadth-first search items and 200 parent items.
\item Tower of Hanoi: 7 to 14 disks. These eight inputs were also used during development, so they are not a test.
\end{itemize}
SATLIB and PlanBench come without a separate test split, so the split is ours.

\subsection{Scoring}
\begin{itemize}
\item Sudoku, mazes and BIG-Bench: the text must equal the reference, character for character. Separately from the graders of the test folder, every Sudoku answer was checked to be a valid grid that keeps the given digits.
\item SATLIB: a satisfying assignment must be written as \code{SAT} and one literal per variable, in order, with single spaces and no plus signs or leading zeros, and must satisfy every clause. The answer \code{UNSAT} is judged by the label of the set.
\item PlanBench: the plan is replayed and must be legal, reach the goal and end with the line \code{[PLAN END]} and nothing after it. It need not be the reference plan or the shortest one.
\item GraphWalks: the answer must have the form \code{Final Answer: [...]} with the nodes (ten lowercase hexadecimal digits each) separated by a comma and a space, and the set of nodes must equal the reference, without repeated nodes.
\item CLRS-Text: the text must equal the part of the reference after its last \code{ | }, or the whole reference if it has none; line feeds at the end of the reference are removed. Only final answers are scored.
\end{itemize}
The counts come from \code{run\_test.py} for CLRS-Text and \code{run\_bench.py} for the rest. The second is more tolerant than the rules above, for example with spaces at the ends of an answer. All saved answers were therefore graded again by the rules above, with \code{regrade.py}, and those of CLRS-Text with \code{clrs\_analysis.py}. The counts are the same.

\subsection{Results}
\begin{table}[ht]
\renewcommand{\arraystretch}{1.2}
\small
\begin{tabular}{p{0.40\textwidth}|p{0.2\textwidth}|r|r}
Benchmark, evaluated items & Correct & Median loops & Maximum loops\\\hline
Sudoku-Extreme \cite{sudoku}, all 81 digits & 422,786 of 422,786 & 705,079 & 33,849,244\\
Maze-Hard $30\times30$ \cite{maze}, full grid & 1,000 of 1,000 & 80,314 & 96,312\\
Random 3-SAT, SATLIB \cite{satlib}: uf20-91, uf50-218, uuf50-218 & 2,700 of 2,700 (900 each) & 216,259 & 1,001,720\\
PlanBench \cite{planbench}, plan generation & 1,000 of 1,000 (400, 400, 200) & 36,872 & 136,521\\
BIG-Bench Hard \cite{bbh}, Boolean Expressions & 250 of 250 & 701 & 749\\
BIG-Bench Hard \cite{bbh}, Dyck Languages & 250 of 250 & 4,212 & 9,793\\
BIG-Bench Extra Hard \cite{bbeh}, Web of Lies & 180 of 180 & 676,414 & 1,858,247\\
BIG-Bench Extra Hard \cite{bbeh}, Shuffled Objects & 180 of 180 & 143,370 & 185,421\\
CLRS-Text \cite{clrs}, final answers of all 30 tasks, five test splits & 501,561 of 502,800, Table~\ref{tab:clrs} & 15,286 & 1,567,944
\end{tabular}
\caption{Results of the first network. The same weight file is used for all rows. The PlanBench count is 400 Blocksworld, 400 Mystery Blocksworld and 200 Logistics items.}\label{tab:main}
\end{table}

A loop is one pass through the block, and the last pass, which changes nothing, is counted. Medians are taken over all items of a row, with the mean of the two middle values for an even number, rounded to whole loops. The count files of the test folder have the upper middle value instead, per task and split for CLRS-Text and per run for the rest, so the medians of Table~\ref{tab:main} cannot be rebuilt from them alone; the maxima and the counts can. All rows of Table~\ref{tab:main} together have 929,907 correct answers out of 931,146 items; the difference is the 1,239 CLRS-Text errors of Section~\ref{sec:clrs}.

The answer is the text of the final state: no intermediate steps are scored, and the prompt is the only input.

\subsection{CLRS-Text by task}\label{sec:clrs}
On 27 of the 30 tasks every output equals the final answer of the reference in all five test splits. The counts of the other three tasks, and of all 30 together, are in Table~\ref{tab:clrs}. The counts of all tasks are in Appendix~\ref{app:clrs}.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.2}
\small
\begin{tabular}{l|r|r|r|r}
Split & \code{graham\_scan} & \code{jarvis\_march} & \code{dag\_shortest\_paths} & all 30 tasks\\\hline
1 & 3,870 of 4,100 & 1,283 of 1,300 & 2,296 of 2,300 & 100,149 of 100,400\\
2 & 3,866 of 4,100 & 1,372 of 1,400 & 2,298 of 2,300 & 100,336 of 100,600\\
3 & 3,887 of 4,100 & 1,380 of 1,400 & 2,298 of 2,300 & 100,365 of 100,600\\
4 & 3,895 of 4,100 & 1,477 of 1,500 & 2,297 of 2,300 & 100,569 of 100,800\\
5 & 3,882 of 4,100 & 1,367 of 1,400 & 2,293 of 2,300 & 100,142 of 100,400\\\hline
All & 19,400 of 20,500 & 6,879 of 7,000 & 11,482 of 11,500 & 501,561 of 502,800\\
 & (94.63\,\%) & (98.27\,\%) & (99.84\,\%) & (99.75\,\%)
\end{tabular}
\caption{CLRS-Text, the three tasks with differences, and the total.}\label{tab:clrs}
\end{table}

All 1,239 differences are counted as errors: 1,100 in \code{graham\_scan}, 121 in \code{jarvis\_march} and 18 in \code{dag\_shortest\_paths}, and 251, 264, 235, 231 and 258 in the five splits. The prompts of these three tasks print their numbers with at most three significant digits, and the errors are consistent with references that were computed before this rounding:
\begin{itemize}
\item All 502,800 outputs of the network agree with \code{oracle.py}, which computes the final answer from the numbers as printed. On the 1,239 errors a second calculation with fractions gives the same answers.
\item For each of the 1,239 prompts there are two candidate inputs that print to exactly this prompt when numbers are shown with three significant digits. With the tie rules of \code{oracle.py}, one gives the reference and the other gives the output of the network. Under this model of the printing, the prompt does not determine the answer. The original inputs are not known. In one \code{jarvis\_march} item (split 2, row 65,646, counted from zero) the second candidate has three points on a line. There the walk around the points can close early, so its output need not be the full convex hull.
\end{itemize}
It was known before the runs that the printed inputs of these three tasks are rounded and do not always determine the reference answer. The routines produce the final answers, not the intermediate steps of the reference, and need not follow the named algorithm; the four sorting tasks, for example, share one routine.

\subsection{GraphWalks and the Tower of Hanoi}
The second weight file answers 200 of 200 breadth-first search items and 200 of 200 parent items of the long GraphWalks prompts \cite{graphwalks} (256K to 1M tokens). In each task, 100 items need between 12.6 and 13.9 million loops and the other 100 between 51 and 55.5 million; the largest loop counts in the count files are 55,445,878 (search) and 54,012,973 (parents). The first weight file also solves the Tower of Hanoi with 7 to 14 disks in the minimum number of moves ($2^n-1$, 8 of 8 inputs, at most 2,294,081 loops). These eight inputs were used during development too, so they are not a test.

\section{Comparison with other work}\label{sec:compare}

In \cite{lwsp}, transformers with written weights solve tasks from all these benchmarks with a separate network for each task (Section~\ref{sec:intro}). The separate networks are much faster: the maze network there runs 1,800 loops, twice the number of cells, and each loop updates all cells in parallel, while one loop here is one instruction and the median for a maze is 80,314 loops. What is added here is that one network holds all tasks, that it covers all 30 tasks of CLRS-Text, and that the whole test file of Sudoku-Extreme was run. Combining many written modules in one transformer is named there as open. Here the routines for the tasks are joined by a linker into one program, which is compiled to one network.

Computers inside transformers are known. Looped transformers that execute programs were constructed in \cite{gian}. A looped computer with 22 instructions in 8 layers that runs programs compiled from C, held in the state, is given in \cite{loom}; its examples include a Sudoku solver. The transformer of \cite{tvm} executes arbitrary WebAssembly programs, given in the prompt or built into the weights, and its examples also include a Sudoku solver. Such a machine could in principle hold all solvers used here. The machine of Section~\ref{sec:machine} is an accumulator machine with twelve instructions, and here the programs are inside the weights.

A trained transformer is studied in \cite{micropy}: a model with 59.5M parameters is trained to execute programs of a small language, MicroPy, that are given in the prompt, predicting the execution step by step, and it carries over to held-out programs written by hand, including SAT verification and solving. Here the setting is the converse: the weights are written instead of trained, and the programs are inside the weights, so that the prompt holds only the task.

The contribution of this paper is a concrete network and its measurement: one weight file for the tasks of Table~\ref{tab:main}, with the counts given there. To our knowledge, no single network, trained or written, was reported before with these results on all of these tasks.

\section{Scope and limits}\label{sec:limits}
\begin{itemize}
\item This is a construction and not learning. The counts measure this network. They make no statement about what training finds, and a machine that runs programs could in principle hold any solver.
\item One prompt format per task, ASCII only. Each routine has its own input limit (Table~\ref{tab:limits}), and a prompt in another wording is outside the scope. The dispatcher decides from the first characters of the prompt. The runners of the tests do not check the limits.
\item For CLRS-Text only the final answers are produced, not the intermediate steps; 501,561 of 502,800 are equal to the reference, and every difference is counted as an error. The prompts of three tasks print rounded numbers (Section~\ref{sec:clrs}).
\item There is no general proof here that the arithmetic stays exact on every input. Proposition~\ref{prop:pass} and Proposition~\ref{prop:float} cover one pass of the block on an admissible state. That the compiled programs stay inside the admissible states, that the compiler preserves the meaning of the programs, and that each routine is correct on every input of its format are not proved; the evidence is the test counts.
\item The development data are named in Section~\ref{sec:tests}. SATLIB and PlanBench have no separate test split, so the split is ours; each BIG-Bench Hard count includes three public examples used during development; the Tower of Hanoi inputs were used during development and are not a test. The prompt for SATLIB is our own.
\item Each item was run once. The GraphWalks results use a second weight file, with the same block design, a longer context, its own program and larger constants (Section~\ref{sec:compile}).
\item The medians of Table~\ref{tab:main} cannot be rebuilt from the count files alone (Section~\ref{sec:tests}).
\end{itemize}
The scripts of the numerical tests, the compiler, the programs and the count files are in the repository \cite{laif}.

\section*{Use of AI}
The programs, the network, the proofs and the text were developed with the help of Claude (Anthropic). The author chose the problem and is responsible for the content.

\appendix
\section{The instruction table}\label{app:isa}
Table~\ref{tab:isa} lists the twelve instructions with the fields that the fetch layer writes for each (Section~\ref{sec:block}). The entry ``none'' means that all other fields are $0$. The entry $\co{pc}$ is the value added to the program counter at fetch, for an instruction at address $i$.

\begin{table}[!ht]
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{l|l|l|l}
Instruction & Effect & $\co{pc}$ field & Other nonzero fields\\\hline
$\mathrm{LDA}\ k[,X]$ & $a\leftarrow\mathrm{mem}_\varepsilon$ & $1$ & $\co{base}=k$, $\co{idx}=\iota$, $\co{reset}=1$\\
$\mathrm{STA}\ k[,X]$ & $\mathrm{mem}_\varepsilon\leftarrow a$ & $1$ & $\co{base}=k$, $\co{idx}=\iota$, $\co{store}=-1$\\
$\mathrm{ADD}\ k[,X]$ & $a\leftarrow a+\mathrm{mem}_\varepsilon$ & $1$ & $\co{base}=k$, $\co{idx}=\iota$\\
$\mathrm{SUB}\ k[,X]$ & $a\leftarrow a-\mathrm{mem}_\varepsilon$ & $1$ & $\co{base}=k$, $\co{idx}=\iota$, $\co{sub}=1$\\
$\mathrm{LDI}\ k$ & $a\leftarrow k$ & $1$ & $\co{hi},\co{lo}$ with $k=\co{hi}R+\co{lo}$, $\co{reset}=1$\\
$\mathrm{ADI}\ k$ & $a\leftarrow a+k$ & $1$ & $\co{hi},\co{lo}$ with $k=\co{hi}R+\co{lo}$\\
$\mathrm{TAX}$ & $x\leftarrow a$ & $1$ & $\co{tax}=1$\\
$\mathrm{TXA}$ & $a\leftarrow x$ & $1$ & $\co{txa}=1$, $\co{reset}=1$\\
$\mathrm{JMP}\ k$ & $\mathrm{pc}\leftarrow k$ & $k-i$ & none\\
$\mathrm{JN}\ k$ & $\mathrm{pc}\leftarrow k$ if $a<0$ & $1$ & $\co{jn}=k-i-1$\\
$\mathrm{JZ}\ k$ & $\mathrm{pc}\leftarrow k$ if $a=0$ & $1$ & $\co{jz}=k-i-1$\\
$\mathrm{HLT}$ & halt & $0$ & $\co{halt}=1$
\end{tabular}
\caption{The instruction set and the fields written by the fetch layer.}\label{tab:isa}
\end{table}

\section{CLRS-Text: counts of all tasks}\label{app:clrs}
Table~\ref{tab:clrsall} gives the counts of all 30 tasks over the five test splits.

\begin{table}[!ht]
\renewcommand{\arraystretch}{1.05}\footnotesize
\begin{tabular}{l|r|r|r}
Task & Items (five splits) & Correct & Maximum loops\\\hline
\code{activity\_selector} & 28,000 & 28,000 & 42,856\\
\code{articulation\_points} & 11,200 & 11,200 & 69,851\\
\code{bellman\_ford} & 21,900 & 21,900 & 1,567,944\\
\code{bfs} & 28,500 & 28,500 & 433,724\\
\code{binary\_search} & 30,500 & 30,500 & 16,584\\
\code{bridges} & 2,500 & 2,500 & 13,020\\
\code{bubble\_sort} & 5,500 & 5,500 & 7,784\\
\code{dag\_shortest\_paths} & 11,500 & 11,482 & 144,074\\
\code{dfs} & 12,500 & 12,500 & 123,085\\
\code{dijkstra} & 16,300 & 16,300 & 726,438\\
\code{find\_maximum\_subarray\_kadane} & 30,500 & 30,500 & 143,936\\
\code{floyd\_warshall} & 5,500 & 5,500 & 611,499\\
\code{graham\_scan} & 20,500 & 19,400 & 568,328\\
\code{heapsort} & 6,000 & 6,000 & 8,408\\
\code{insertion\_sort} & 16,500 & 16,500 & 20,476\\
\code{jarvis\_march} & 7,000 & 6,879 & 136,336\\
\code{kmp\_matcher} & 30,500 & 30,500 & 19,129\\
\code{lcs\_length} & 6,000 & 6,000 & 22,706\\
\code{matrix\_chain\_order} & 6,000 & 6,000 & 631,489\\
\code{minimum} & 30,500 & 30,500 & 16,322\\
\code{mst\_kruskal} & 4,600 & 4,600 & 30,208\\
\code{mst\_prim} & 16,400 & 16,400 & 225,129\\
\code{naive\_string\_matcher} & 30,500 & 30,500 & 19,237\\
\code{optimal\_bst} & 5,500 & 5,500 & 1,185,679\\
\code{quickselect} & 30,500 & 30,500 & 30,397\\
\code{quicksort} & 6,100 & 6,100 & 8,926\\
\code{segments\_intersect} & 30,500 & 30,500 & 5,344\\
\code{strongly\_connected\_components} & 9,300 & 9,300 & 70,172\\
\code{task\_scheduling} & 28,500 & 28,500 & 43,406\\
\code{topological\_sort} & 13,500 & 13,500 & 113,107\\\hline
all 30 tasks & 502,800 & 501,561 & 1,567,944
\end{tabular}
\caption{CLRS-Text, final answers by task: evaluated items, correct answers and the largest number of loops over the five test splits.}\label{tab:clrsall}
\end{table}

\end{document}